\documentclass[a4paper,11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,microtype,booktabs,mathtools}
\usepackage[margin=26mm,top=26mm,bottom=25mm,footskip=13mm]{geometry}
\usepackage[table]{xcolor}
\definecolor{ink}{RGB}{21,59,89}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Half-selection networks with leading coefficient one},pdfauthor={Atsuki Sato}}
\usepackage{fancyhdr}
\newtheoremstyle{result}{7pt}{7pt}{\normalfont}{}{\sffamily\bfseries\color{ink}}{.}{0.6em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink}Half-selection networks with leading coefficient one\par}
  \vspace{0.5em}{\large Atsuki Sato\par}
\end{center}
\begin{abstract}
We prove that $n\log_2 n+O(n)$ comparators suffice to separate the largest
$n/2$ keys from the smallest $n/2$ keys for every even $n$.
Jimbo and Maruoka obtained $c n\log_2 n+O_c(n)$ for every fixed
$c>3/\log_2 3$, with logarithmic depth. We consider size alone.
The key step is a network on $N$ wires that, on inputs with few ones,
guarantees zeros at $k\ge N/2$ fixed outputs using at most
$k\log_2 N+O(N)$ comparators. The dependence on $k$ allows us to
apply the same construction recursively to the remaining wires.
\end{abstract}

\noindent{\sffamily\bfseries Problem setting.}\quad
A comparator replaces two keys by their minimum and maximum on designated
wires. A network fixes every comparison and every wire connection before
seeing the input. For $n=2N$, the goal is to put the smallest $N$ keys on
the left and the largest $N$ on the right. For example, a valid output is
\[
  (4,1,3,6,2,5)\quad\longmapsto\quad
  (\underbrace{2,1,3}_{\text{left}}\mid\underbrace{6,4,5}_{\text{right}}).
\]
Each left key must be at most every right key. Ties are allowed, and
the order within either half is immaterial. Let $H(n)$ be the minimum
number of comparators in a network that succeeds on every input.
Fixed permutations of wires are free. We impose no depth restriction.

\begin{theorem}[Half selection]\label{main}
There is an absolute constant $C$ such that, for every even $n\ge2$,
\[
  \boxed{\displaystyle H(n)\le n\lfloor\log_2 n\rfloor+Cn.}
\]
The same network for a given $n$ works over every linearly ordered set.
\end{theorem}

\noindent{\sffamily\bfseries Leading coefficients.}\quad
The table compares upper bounds for this problem, also called
\emph{classification}. We write $\lg=\log_2$ throughout.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Source & Size bound & Coefficient of $n\lg n$\\
\midrule
Pippenger (1990) \cite{tr} & $(2+o(1))n\lg n$ & $2$\\
Jimbo and Maruoka (1992, 1996) \cite{isaac,jm} & $c n\lg n+O_c(n)$ & any fixed $c>3/\lg 3$\\
\rowcolor{ink!7}
\textbf{This work} & $\boldsymbol{n\lg n+O(n)}$ & $\boldsymbol{1}$\\
\bottomrule
\end{tabular}
\end{center}
\noindent The threshold $3/\lg 3$ is approximately $1.89279$. In the second row
the linear term may depend on the chosen $c$. The last row achieves
$c=1$ with a linear remainder. The first row uses Section~6 of the
technical report \cite{tr}, as discussed in Section~\ref{intro}.

\newpage
\section{Introduction}\label{intro}
The challenge in half selection is to eliminate the last few misplaced
keys without paying for a full sort. A linear number of comparisons can
make each half almost correct. To finish the job, we will identify many
output positions whose contents are guaranteed to be on the correct side.
These positions can be specified before the network runs.

Pippenger \cite{tr} used partial classification followed by recursion on
the undecided outputs. For $k$ outputs certified on each side, his
partial classifier uses at most $(4+\varepsilon)k\lg k$ comparisons
for each fixed $\varepsilon>0$ at sufficiently large widths.
This gives the base-two coefficient $2$ in the first row on page~1.%
\footnote{The online journal abstract \cite{journal} displays $2n\log_e n$.
We use the bound proved in the technical report \cite{tr}, also quoted
in this form by Jimbo and Maruoka \cite{jm}.}
Jimbo and Maruoka \cite{isaac,jm} reduced the coefficient to any fixed
$c>3/\lg 3$. The journal version also gives depth $O(\lg n)$.

We keep the recursion and change how the partial classifier works.
On $2N$ wires it will cost $2k\lg N+O(N)$ comparisons to certify $k\ge N/2$
outputs on each side. We use a finite probabilistic argument to choose
the wiring. Finding it efficiently is a separate question.

\paragraph{Balanced inputs suffice.}
Call a binary input of length $2N$ balanced if it contains $N$ ones.
It suffices to put all the zeros on the left on every balanced input.
Indeed, suppose some left output exceeds some right output $a$.
Replacing each key $z$ by $\mathbf{1}_{z>a}$ commutes with every comparator
and gives a left one and a right zero. If the binary input has at most
$N$ ones, raise some zeros to ones to balance it. Monotonicity preserves
the left one. If it has more than $N$ ones, lower some ones to zeros.
The right zero persists. Either case contradicts correctness on balanced
inputs. Comparators preserve the multiset of keys, so this argument
also covers ties.

\begin{lemma}[Sparse compaction]\label{compact}
There is an integer $L\ge 2$ such that for every $N\ge1$ there are an
integer $N/2\le k\le N$ and a network on $N$ wires of size at most
\[
                 kK+N,\qquad K=\lfloor\lg N\rfloor+1,
\]
whose first $k$ outputs are zero whenever the input has at most $N/L$ ones.
\end{lemma}

\noindent The important feature is the factor $k$. Suppose, for example,
that we certify exactly half the outputs at every recursive call.
Charging all $N$ wires for $\lg N$ levels at each call would yield a
geometric sum with leading coefficient two. Charging only the $k$
certified wires gives coefficient one, provided the work already done
on the other wires totals only $O(N)$ at this call.

\paragraph{How we obtain the factor $k$.}
We group active wires into packets and count packets containing a one.
A stage with $m$ active wires uses at most $mj$ comparators. Its goal
is to reduce the occupancy bound by a factor close to $2^j$.
A local comparison tree supplies a certificate of $2^j$ distinct input
ones for each retained one. We permute the wires so that
certificates from too many distinct blocks cannot all fit inside
the allowed number of old packets. We choose the stages so that
the rounding of the packet counts and the cost of wires leaving early
both fit within the linear remainder.

\newpage
\section{From sparse compaction to half selection}\label{reduction}

\begin{lemma}[Initial comparisons]\label{initial}
For integers $L\ge2$ and $N\ge1$, there is a sequence of $a=3L^2$
perfect matchings between the two halves, with repetitions allowed,
such that comparing along them, with minima sent left,
leaves at most $N/L$ ones on the left and $N/L$ zeros on the right
on every balanced input.
\end{lemma}
\begin{proof}
Choose the matchings independently and uniformly. Fix sets $A$ on the
left and $B$ on the right, each of size greater than $N/L$. In one
matching, expose the partners of $A$ without replacement. After each
miss the fraction of remaining partners in $B$ can only increase.
The probability that all matchings miss $A\times B$ is therefore at most
\[
 (1-|B|/N)^{a|A|}\le (1-1/L)^{3LN}\le 2^{-3N}.
\]
There are at most $4^N$ pairs of sets. Fix a family that misses none.
Compare along the union of its edges in any fixed order, using at most
$aN$ comparators. Repeated edges may be omitted.

Now take $A$ to be the final positions of the left ones and $B$ those
of the right zeros. These sets have equal size by balance. Left bits
can only decrease and right bits can only increase. Thus every position
in $A$ held a one throughout, and every position in $B$ held a zero
throughout. No comparison joined the two sets, so their size is at most
$N/L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} assuming Lemma~\ref{compact}]
Fix $L$ from Lemma~\ref{compact} and apply Lemma~\ref{initial}. Use the
compactor on the left and its dual on the right, interchanging the two
output directions of each comparator. On binary inputs this dual computes
the complement of the compactor applied to complemented bits.
We obtain $k$ fixed zeros on the left and $k$ fixed ones on the right.
The other $2(N-k)$ wires contain exactly $N-k$ ones. Recursively separate
them, leaving the $2k$ fixed outputs untouched. The widths of all calls
depend only on $N$ and the chosen networks.

Writing $S(2N)$ for the resulting size, we have $S(0)=0$ and
\[
 S(2N)\le aN+2(kK+N)+S(2(N-k)).
\]
Since $K=\lfloor\lg(2N)\rfloor$, every logarithmic charge in a smaller
call is at most $K$ per certified wire. With $C=a+3$, induction gives
\begin{align*}
 S(2N)&\le (a+2)N+2kK+2(N-k)(K+C)\\
       &\le 2N(K+C),
\end{align*}
where $2k\ge N$. The empty call contributes zero. The balanced-input
argument in Section~\ref{intro} proves the claim for arbitrary keys.
\end{proof}

\noindent It remains to prove Lemma~\ref{compact}. In that construction,
a wire \emph{set aside} at any stage remains a physical output. It belongs
to the smaller recursive call above. Only the wires still active at the end
of the compactor are certified. The constants are large. For example,
the choices in Section~\ref{schedule} give $C=3L^2+3$ with
$L=1025\cdot 2^{64\cdot 1025^3}$. The gain is asymptotic.

\newpage
\section{A block with short certificates}\label{blocksection}
On bits, a comparator sends the AND of its inputs to the low output and
their OR to the high output. A one at the low output requires two input
ones. Repeating this observation $j$ times can force $2^j$ input ones.
The high outputs are useful too. We continue processing them, but limit
the number of successive high branches to control how many ways a one
can arise.

\begin{lemma}[Local block]\label{block}
For positive integers $j,t$, put $B=2^{4j}$ and $q=2^j$.
There is a network of size at most $Bj$ on $B$ wires, with $b$ designated
outputs set aside and a family $\mathcal C$ of $q$-element sets of input
positions, such that
\[
 b\le 11^j+B(4j+1)2^{-t},
 \qquad |\mathcal C|\le 2^{4j+2tq}.
\]
If any retained output is one, then all positions of some
$S\in\mathcal C$ carry input ones.
\end{lemma}

\begin{proof}
Start with one bundle of $B$ wires. Split a bundle by comparing disjoint
pairs and grouping the low outputs into one child and the high outputs
into the other. Each child has half the parent's width. Apply the following
rules separately to each branch, starting at depth zero.
\begin{itemize}
\setlength{\itemsep}{1pt}
\item Set the bundle aside if the branch reaches depth $4j$ or takes
      $t$ consecutive high steps.
\item Otherwise retain the bundle if the branch has taken $j$ low steps.
\item In all other cases split the bundle again.
\end{itemize}
The rules depend only on the branch. Every split costs the width of
its low child. Counting the final output positions below each low child
charges each position at most $j$ times, so the total cost is at most $Bj$.

\paragraph{Outputs set aside.}
Extend each stopped branch to depth $4j$ for counting purposes. A bundle
at depth $d$ accounts for $2^{4j-d}$ binary words, exactly its width.
A word from a bundle set aside either has a run of $t$ high steps or has
at most $j$ low steps. At most $4jB2^{-t}$ words have such a run, by
counting its possible starting positions. The second count is at most
\[
  \sum_{i=0}^{j}\binom{4j}{i}
    \le 2^j(1+1/2)^{4j}=(81/8)^j\le 11^j.
\]

\paragraph{Certificates.}
Trace a retained one backwards. At a low step take both parents of
every traced position. At a high step choose one parent carrying a one.
At each level the traced positions belong to a single child bundle,
so they come from disjoint pairs. Their number doubles at each low step
and ends at exactly $q$. Between doublings, including the two ends,
each traced position needs at most $t$ binary choices.
The total is at most $t(1+2+\cdots+2^j)<2tq$.
The output position uses $4j$ bits. Taking all possible traces, with
choices read in a fixed order and padded to length $2tq$, proves the bound.
\end{proof}

\newpage
\section{Arranging the blocks}\label{schedule}
We now build the compactor for a fixed width $N$. A \emph{packet} is a
group of active wires of a common width $D$. It is \emph{occupied} if at
least one of its bits is one. The point of counting packets is that one
certificate suffices to account for an occupied packet, regardless of
how many of its outputs are one.

\paragraph{Schedule.}
We use the absolute constants and levels
\[
 T=1024,\qquad X_t=64t^3,\qquad L=(T+1)2^{X_{T+1}}.
\]
Recall $K=\lfloor\lg N\rfloor+1$. When $K<X_{T+1}$ we have $N<L$,
so the identity network certifies all $N$ outputs. Otherwise start at
$t=T$. A stage starts at $x=X_t$ with $X_{t+1}\le K$ and uses the increment
\[
 j=\begin{cases}
 X_{t+1}-x & \text{if } X_{t+2}\le K,\\
 K-x & \text{otherwise}.
 \end{cases}
\]
In the first case continue at $t+1$. In the second case stop after this
stage. This choice absorbs any short final increment into the preceding
one. In particular $X_{t+1}\le x+j\le X_{t+2}$, and
\begin{equation}\label{range}
 192t^2\le j\le2048t^2,\qquad 8192t^2+5j+2\le q=2^j.
\end{equation}
The first two bounds follow by expanding the cubes. For the last one,
use $2^j\ge128j$ for $j\ge15$.

\paragraph{Invariant.}
At the start of a stage there are $P$ packets of $D$ wires each, with
$m=PD$ active wires. We require
\begin{equation}\label{width}
  N/2+N/t\le m\le N,\qquad D\le 2^{8192t^2}.
\end{equation}
We allow at most $V(t,x)$ occupied packets, where
\[
 V(t,x)=\left\lfloor\frac{Nt}{(t+1)2^x}\right\rfloor .
\]
Initially $P=N$ and $D=1$. The allowed input weight $\lfloor N/L\rfloor$
is at most $V(T,X_T)$. At the end we will have $V(t+1,K)=0$ since
$N<2^K$. The factor $t/(t+1)$ gives a little slack at every step while
keeping the final exponent exactly $K$.

\paragraph{One stage.}
Permute the active wires into $R=\lfloor m/B\rfloor$ full blocks of
$B=2^{4j}$ wires and set aside any remainder. Apply Lemma~\ref{block}
to each block. Its $E=B-b$ retained outputs form one new packet.
The new width $m'=RE$ is at most $m$, the cost is at most $mj$, and
$E\le B\le 2^{8192(t+1)^2}$ by \eqref{range}. We next choose the
permutation to preserve the occupancy bound. Section~\ref{loss} checks
the remaining width and the total cost.

\newpage
\section{A single permutation for all inputs}\label{permutation}

\begin{lemma}[Occupancy after one stage]\label{shuffle}
Under \eqref{range} and \eqref{width}, the stage of Section~\ref{schedule}
admits a fixed permutation that maps every input with at most
$v=V(t,x)$ occupied packets to an output with at most $V(t+1,x+j)$
occupied new packets.
\end{lemma}
\begin{proof}
Put $u=V(t+1,x+j)+1$. We want to rule out $u$ occupied new packets.
First note that the old packets are very sparse. Indeed,
\begin{equation}\label{sparse}
 z=\frac vP\le\frac{N}{2^xP}\le 2D\,2^{-64t^3}\le 2^{-32t^3},
\end{equation}
using $N\le 2PD$, the bound on $D$ and $t\ge1024$. In particular
$v\le P$. The cases $v=0$ and $u>R$ are immediate, so suppose $v>0$
and $u\le R$.

Choose a uniform random permutation of the $m$ active wires.
If there is a failing input, choose $u$ occupied new packets, one
certificate from each of their blocks, and a set of exactly $v$ old
packets covering all input ones. For any such choices, the $qu$ distinct
certificate positions must have their preimages among the $vD$ wires of
the chosen old packets. Sampling without replacement gives probability
at most $(vD/m)^{qu}$. A union bound over the choices gives
\begin{equation}\label{union}
 \Pr[\text{some input fails}]
 \le \binom Ru |\mathcal C|^u \binom Pv z^{qu}.
\end{equation}
Thus the argument covers all contents of the old packets at once.

To estimate \eqref{union}, we use both floors in the direction that
helps us. From $v\le Nt/((t+1)2^x)$ and
$u>N(t+1)/((t+2)2^{x+j})$ we get
\[
 v(t+1)^2\le uq\,t(t+2),\qquad
 e:=qu-u-v\ge \frac{qu}{(t+1)^2}-u\ge\frac{qu}{4t^2}.
\]
The last inequality uses $q\ge2(t+1)^2$ and $(t+1)^2\le2t^2$.
This positive exponent is what remains after paying for both binomial
coefficients. Indeed, $\binom ab\le(4a/b)^b$ for $1\le b\le a$
by the binomial theorem applied to $(1+b/a)^a\le\exp(b)$.
Since $R\le PD$ and $v\le qu$, we have $(4R/u)z\le4Dq$. Consequently
\begin{align*}
 \binom Ru|\mathcal C|^u\binom Pv z^{qu}
 &\le (4Dq|\mathcal C|)^u\,4^v\,z^e\\
 &\le 2^{(2t+3)qu-32t^3e}
 \le 2^{(3-6t)qu}<1 .
\end{align*}
Here $4Dq|\mathcal C|\le 2^{2+8192t^2+5j+2tq}\le 2^{(2t+1)q}$
by Lemma~\ref{block} and \eqref{range}, and $2v\le2qu$.
We can therefore fix a permutation for which no input fails.
\end{proof}

\newpage
\section{The cost of wires set aside}\label{loss}
The preceding argument bounds the number of occupied packets, independently
of how many wires we retain. We now show that most wires remain active,
and that the comparisons spent on those leaving early have small total cost.

\begin{lemma}[Loss per stage]\label{discard}
If $\ell=m-m'$ wires are set aside at the stage starting at $x=X_t$, then
\[
             \ell(x+j+1)\le \frac{N}{t(t+1)} .
\]
\end{lemma}
\begin{proof}
The incomplete block costs fewer than $B$ wires, and the full blocks
set aside $Rb$ wires. Since $4j+t\le X_t\le K-1$ by \eqref{range} and
$t\ge1024$, we have $B2^t\le N$. Also $11^j2^t\le B$ since $j\ge2t$
and $2\cdot 11^2\le16^2$. By Lemma~\ref{block} and $RB\le N$,
\[
 \ell 2^t\le B2^t+R\bigl(11^j2^t+B(4j+1)\bigr)\le N(4j+3).
\]
Now $4j+3\le 2^{14}t^2$, $x+j+1\le 2^{12}t^3$ and $t(t+1)\le2t^2$.
Their product is at most $2^{27}t^7\le 2^t$. The last inequality holds
at $1024$ and persists because $(1+1/t)^7<2$. This proves the claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{compact}]
Section~\ref{schedule} settled the identity case. Assume $K\ge X_{T+1}$
and use the given schedule, fixing each permutation by
Lemma~\ref{shuffle}. The initial width satisfies \eqref{width}. At every
stage Lemma~\ref{discard} gives
\[
 m'\ge N/2+N/t-N/(t(t+1))=N/2+N/(t+1),
\]
which maintains the width condition. At exponent $K$ there are no
occupied packets. The final $k$ active wires are all zero and $k\ge N/2$.

For the size, write $m_t$ and $j_t$ for the active width and increment
at stage $t$, and $\ell_t$ for its loss. The stage costs at most $m_t j_t$.
Each final wire contributes $K-X_T$ to the sum of these bounds, and a
wire set aside at stage $t$ contributes $X_t+j_t-X_T$. Hence
\[
 \sum_t m_t j_t
 \le kK+\sum_t\ell_t(X_t+j_t+1)
 \le kK+N\sum_{t=T}^\infty\frac1{t(t+1)}
 = kK+N/T.
\]
This proves the claimed bound and completes the proof of Theorem~\ref{main}.
\end{proof}

\end{document}